\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=24mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{lmodern,amssymb}
\usepackage{microtype,booktabs,fancyvrb,fancyhdr,tikz}
\usetikzlibrary{decorations.markings,arrows.meta}
\definecolor{ink}{HTML}{174958}
\definecolor{warm}{HTML}{A14C23}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The spherical cube and the least-perimeter partition of the sphere into six equal areas},
 pdfsubject={A quadrilateral isoperimetric inequality on the unit sphere}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\la}{\lambda}
\newcommand{\file}{\texttt{check\_cube.py}}
\newcommand{\Area}{\mathcal A}
\newcommand{\Net}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\mi}{\mathrm i}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\hypersetup{pdfauthor={Beniamin Bogosel}}
\begin{center}
{\LARGE\bfseries The spherical cube and the least-perimeter partition\\[3pt]
of the sphere into six equal areas\par}
\medskip
{\large Beniamin Bogosel\par}
\end{center}
\begin{abstract}
We give a computer-assisted proof of the conjecture that every partition
of the unit sphere into six equal areas has total interface length at least
\(12\arccos(1/3)\), with equality only for the spherical cube. The six sets
may be disconnected. We prove a local inequality
for closed walks by assigning to each arc a signed area correction bounded in
proportion to its length. This correction cancels across interfaces. Near a
regular square, a polar-coordinate estimate relates the square of the area
correction to the length lost on replacing the arc by its chord. The remaining
scalar inequalities are verified by integer interval arithmetic.
\end{abstract}

\section{Introduction}

How short can a network on the unit sphere be if it must separate six equal
areas? Projecting a cube radially from its center gives six congruent
geodesic squares. The vertices are \((\pm1,\pm1,\pm1)/\sqrt3\), and adjacent
vertices have inner product \(1/3\). Thus each square has area \(A\) and
perimeter \(p\), where
\[
 A=\frac{2\pi}{3},\qquad p=4\arccos(1/3).
\]
The twelve edges have total length \(3p\). We call this partition the
\emph{spherical cube}.

A partition \(\mathcal E=(E_1,\ldots,E_6)\) consists of measurable subsets of
\(\Sph\) of finite perimeter, pairwise disjoint and covering the sphere up to
area zero. Write \(|E|\) for spherical area and \(P(E)\) for intrinsic
perimeter. The functional
\[
 J(\mathcal E)=\frac12\sum_{j=1}^6 P(E_j)
\]
counts each interface once. We impose no hypothesis on the topology of the sets.

\begin{thm}[Six equal areas]\label{global}
If \(|E_j|=2\pi/3\) for \(1\le j\le6\), then
\[
 J(\mathcal E)\ge 12\arccos(1/3).
\]
Equality holds precisely for the spherical cube, up to an isometry of the
sphere, a permutation of the sets and changes on sets of area zero.
\end{thm}

For two equal areas the isoperimetric inequality gives a great circle.
For three equal areas, the double-bubble theorem of Masters gives three
great semicircles meeting at \(120^\circ\) \cite{Masters,Quinn}.
Engelstein proved optimality of the tetrahedral partition for four areas
\cite[Theorem 5.2]{Engelstein}. Hales obtained the dodecahedral partition
for twelve by an inequality sharp at a regular spherical pentagon
\cite[Theorems 2 and 3]{Hales}. The cubical conjecture appears explicitly
in Carroll, Jacob, Quinn and Walters \cite[Section 1]{CJQW}.
For partitions into geodesically convex regions the cubical case
follows from Fejes T\'oth's result \cite[Chapter VII, \S31]{FejesToth},
also discussed by Quinn \cite[Section 1]{Quinn}.

A single label may occupy several components. For six equal areas,
even if the interface is connected
and trivalent, Euler's formula gives only
\[
 \sum_F (4-n_F)=12-2f,
\]
where \(f\) counts the faces and \(n_F\) counts sides with multiplicity.
The right side can be negative. We use \(\sum_F(6-n_F)=12\) instead and
choose the coefficient of area so that the resulting bound is exact on
each square.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\begin{scope}[scale=1.65]
 \fill[ink!4] (0,0) circle (1);
 \foreach \angle in {0,90,180,270}{
   \begin{scope}[rotate=\angle]
    \fill[ink!15] (0,-.002) -- plot[domain=-.57735:.57735,samples=42]
      (\x,{sqrt((1-\x*\x)/2)}) -- cycle;
    \draw[ink,line width=.9pt] plot[domain=-.57735:.57735,samples=42]
      (\x,{sqrt((1-\x*\x)/2)});
   \end{scope}
 }
 \foreach \angle in {45,135,225,315}{
   \draw[ink,line width=.9pt] (\angle:.81649658) -- (\angle:1);
   \fill[ink] (\angle:.81649658) circle (1.45pt);
 }
 \draw[ink!70,line width=.55pt] (0,0) circle (1);
 \node at (0,0) {\small $A=2\pi/3$};
\end{scope}
\begin{scope}[xshift=6cm,
  flow/.style={draw=ink,line width=1pt,postaction={decorate},
  decoration={markings,mark=at position .53 with {\arrow{Stealth[length=2.2mm]}}}}]
 \coordinate (P) at (-2,-.92);
 \coordinate (Q) at (2,-.92);
 \coordinate (R) at (1.72,1.32);
 \coordinate (S) at (-1.72,1.32);
 \def\lower{(P) .. controls (-.8,-1.92) and (.8,-1.92) .. (Q)}
 \def\upper{(R) .. controls (.78,.35) and (-.78,.35) .. (S)}
 \fill[ink!5] (P)--(Q)--(R)--(S)--cycle;
 \fill[ink!23] \lower --cycle;
 \fill[warm!22] \upper --cycle;
 \draw[densely dashed] (P)--(Q) (R)--(S);
 \draw[flow] \lower;
 \draw[flow] (Q)--(R);
 \draw[flow] \upper;
 \draw[flow] (S)--(P);
 \foreach \v in {P,Q,R,S} \fill[ink] (\v) circle (1.45pt);
 \node[ink] at (0,-1.24) {\small $x_1>0$};
 \node[warm!90!black] at (0,1.01) {\small $x_3<0$};
 \node at (0,-.17) {\small $a_g$};
\end{scope}
\end{tikzpicture}
\caption{The spherical cube viewed along a face normal (left). In a gnomonic
projection (right), the dashed chords and the two straight sides bound a polygon of area
\(a_g\). With the orientation shown, the lower arc adds area and the upper
arc removes area.}
\label{fig:arcs}
\end{figure}

The second difficulty is local. Straightening an interface changes the areas
on its two sides by opposite amounts (Figure~\ref{fig:arcs}). Following
Hales's use of signed areas, we truncate these amounts before summation.
Our truncation threshold is proportional to the length of the arc. This
gives a uniform bound even when a walk has many marked points. For a nearly
optimal square, the first variation in perimeter cancels the area correction.
The remaining estimate is quadratic and depends on the length of the
longest side.

Section~\ref{partition} reduces Theorem~\ref{global} to an inequality for
one walk. Sections~\ref{short} and~\ref{polygons} develop the arc and polygon
estimates. Section~\ref{reduction} reduces the local problem to four sides,
and Section~\ref{square} treats equality. Section~\ref{checks} specifies
the finite checks. Section~\ref{scope} discusses stability and the limits of
the argument. Appendix~\ref{code} gives the complete program.

\section{A local inequality and its application to partitions}\label{partition}

\subsection{Signed areas and the correction term}
Give \(\Sph\) its outward orientation. The signed area \(\Area(\Gamma)\)
of an oriented piecewise smooth closed walk is the integral of the area form
over an integral \(2\)-chain with boundary \(\Gamma\), taken modulo \(4\pi\).
The difference of two such fillings represents an integer multiple of
the fundamental class of \(\Sph\). We call the
representative in \((-2\pi,2\pi)\), whenever it exists, the
\emph{principal area}.

Mark \(n\ge1\) successive arcs of lengths \(\ell_i\) on the walk and set
\(L=\sum_i\ell_i\). Vertices may repeat, and arcs may be retraced.
Close the \(i\)-th arc by the reverse of the shortest geodesic between
its endpoints. We call this geodesic the chord, allowing a constant chord.
Let \(x_i\) be the principal area of the resulting loop. If the endpoints
are antipodal or the loop has area class \(2\pi\), assign \(x_i=0\) for
the purpose of the correction. Put
\begin{equation}\label{constants}
 b=\sqrt{2/3},\qquad c=0.105,\qquad \la=0.207,\qquad
 q=\frac{p-2c}{A},\qquad \eps=0.05 .
\end{equation}
All terminating decimals denote exact rational numbers. Define
\[
 \tau_\ell(x)=\max\{-\la\ell,\min\{x,\la\ell\}\},\qquad
 T(\Gamma)=\sum_{i=1}^n\tau_{\ell_i}(x_i).
\]
The contribution of an arc changes sign under reversal, including in the
two exceptional cases. Also \(|T|\le\la L\).

\begin{thm}[Local inequality]\label{local}
Let \(\Gamma\) have principal area \(0<a<2\pi\).
If \(n\ge6\) or \(a\ge\eps\), then
\begin{equation}\label{goal}
 L+bT(\Gamma)\ \ge\ q\min\{a,A\}+c(6-n).
\end{equation}
Equality holds precisely when \(\Gamma\) traverses a regular geodesic
square of area \(A\) once in the positive direction, with exactly its
four corners marked.
\end{thm}

The relation \(qA+2c=p\) ensures equality for the square. The choice of
\(b\) is the derivative of the regular square perimeter with respect to area
at \(A\), as computed in \eqref{der}. The other constants balance
strict inequalities. Increasing \(c\) raises the required perimeter for
triangles and lowers it for pentagons of area \(A\). Increasing \(\la\)
makes positive truncation less frequent but weakens the bound
\(L+bT\ge(1-b\la)L\). The cutoff \(\eps\) must be small enough for face
deletion and large enough for the small-area estimates in
Section~\ref{reduction}. Section~\ref{ranges} gives a certified range
of simultaneous choices.

We first deduce the global result. Write
\[
 C(z)=\sqrt{z(4\pi-z)},\qquad 0\le z\le 2\pi .
\]
The spherical isoperimetric inequality gives \(P(F)\ge C(|F|)\) in this
range \cite[Lemma 3.1]{Engelstein}. The function \(C\) is increasing and
concave, and \(C(z)/z\) decreases for \(z>0\).

\subsection{The interface of a minimizer}
We use the following form of the existence and regularity theorem for
clusters \cite[Theorem 2.3, proof and Section 2.4]{Morgan}
\cite[Theorem 2.1]{Engelstein}. On a smooth compact surface, any finite
list of positive areas summing to the total area admits a least-perimeter
partition into sets of those areas. The labels may be disconnected.
Up to null sets, each minimizer is given by open regions separated by
finitely many smooth arcs of constant geodesic curvature. The arcs meet
only at triple junctions at \(120^\circ\), and smooth closed interfaces
without junctions are allowed.

More precisely, we use the reduced interfaces and take their closure.
On the interior of each separating arc exactly two distinct labels meet.
Each contributes its arclength measure to the perimeter measure, while
the finitely many junctions carry no mass. Thus, writing \(|D\chi_E|\)
for the perimeter measure of \(E\), we have for every Borel set \(B\)
\[
 \mu(B):=\tfrac12\sum_j|D\chi_{E_j}|(B)=\mathcal H^1(B\cap\Net),
 \qquad \operatorname{supp}\mu=\Net .
\]
Indeed, every neighborhood of a junction contains positive lengths of
the incident arcs. This description is unchanged by null modifications.
The cube gives \(\mu(\Sph)=J(\mathcal E)\le3p\).

\begin{lem}\label{connected}
The network \(\Net\) of any minimizing partition is connected.
\end{lem}
\begin{proof}
We detail the sliding argument of Quinn \cite{Quinn}.
Suppose \(\Net\) has several components. Choose a point of its complement
as infinity. In the resulting plane, if a bounded complementary domain
of one component contains another component, pass to that component.
Its bounded complementary domains lie inside the preceding domain.
There are finitely many components, so this procedure ends at a component
\(K\) with no others in its bounded complementary domains.

Let \(D\) be \(K\) together with these bounded domains. It is compact and
connected, and \(\Sph\setminus D\) is connected by construction.
Write \(N'=\Net\setminus K\). The set \(D\) lies in a single component
\(F\) of \(\Sph\setminus N'\). In fact \(F\setminus D\) is connected.
For the open cover \(\Sph=F\cup(\Sph\setminus D)\), the reduced
Mayer--Vietoris sequence gives the exact segment
\[
 0=H_1(\Sph)\longrightarrow\widetilde H_0(F\setminus D)
 \longrightarrow\widetilde H_0(F)\oplus
 \widetilde H_0(\Sph\setminus D)=0 .
\]
Thus \(F\setminus D\) is connected and disjoint from \(\Net\),
so it carries a single label \(j\).

Fill \(D\) temporarily with \(j\), making all of \(F\) one label.
Move the original labeled patch \(D\) by a continuous path of rotations
starting at the identity and ending with some point of \(K\) on \(N'\).
Stop at first contact with \(N'\). Until then the moving patch lies in
\(F\), so reinserting it displaces only label \(j\). Rotation preserves
the area of the patch and of each label inside it. All prescribed areas
therefore persist, including at contact by continuity in \(L^1\).

At first contact the new interface is contained in the union of \(N'\)
and the rotated \(K\). A shared arc of positive length would give a
strictly shorter union, contrary to minimality. Otherwise the contacts
are isolated since both networks consist of finitely many circular arcs.
Away from contact points the outer arcs of the patch separate \(j\)
from a different interior label, and its internal arcs retain both
original labels. The fixed arcs bordering \(F\) still separate \(j\)
from the label on their other side. Thus the open incident half-arcs
remain interfaces. The partition is minimizing, and their endpoints
belong to the support of its interface measure. Even a tangential contact
of two smooth arcs gives four distinct half-arcs, and a junction gives
more. This contradicts regularity.
\end{proof}

\subsection{Eliminating small faces}
A single smooth circle cannot separate six labels of positive area.
Thus \(\Net\) is a connected cubic graph embedded in \(\Sph\).
Its faces are open disks, each with a boundary walk oriented with the face
on the left. A bridge occurs twice in the same walk, in opposite directions.
The oriented boundary agrees with the boundary of the face as a current,
so its area class is the area of that face modulo \(4\pi\).

For a graph \(G\) of this kind, let \(|G|\) denote its length and \(a_F\)
the area of a face. Define
\begin{equation}\label{defect}
 \mathcal D(G)=2|G|-q\sum_F\min\{a_F,A\}-12c.
\end{equation}
Initially each face belongs to one label, so \(a_F\le A\) and
\(\mathcal D(\Net)=2J(\mathcal E)-6p\le0\).
The following operations concern the embedded graph alone. They need
not preserve the six label areas.

\begin{lem}\label{deletion}
After finitely many edge deletions, pruning and suppression of vertices
of degree two, one obtains a connected cubic graph \(G_*\) with
\(0<a_F<2\pi\) and either \(n_F\ge6\) or \(a_F\ge\eps\) for every face.
Moreover, \(\mathcal D(G_*)\le\mathcal D(\Net)\), strictly if any edge
was deleted.
\end{lem}
\begin{proof}
Whenever \(n_F\le5\) and \(a_F<\eps\), choose a longest edge separating
\(F\) from a distinct face. These separating edges, counted once, form
the measure-theoretic boundary of \(F\) up to finitely many points.
Each distinct separating edge occurs at least once in the current
boundary walk, so at most \(n_F\le5\) such edges account for perimeter
at least \(C(a_F)\).
The chosen edge is therefore at least \(C(a_F)/5\) long. It is not a
bridge. Delete it, merging the two faces, even if they share further edges.

By induction each face contains at most one original face of area
at least \(\eps\). This holds initially. At a merger the face of area
below \(\eps\) contains no such original face, and the other contains
at most one by the induction hypothesis.
The original small faces satisfy
\[
 \sum_{a_F<\eps} a_F \le
 \frac{\eps}{C(\eps)}\sum_{a_F<\eps}P(F)
 \le \frac{6p\eps}{C(\eps)} .
\]
Consequently each resulting area is at most \(A+6p\eps/C(\eps)<2\pi\).
Since the total area is \(4\pi\), at least three faces remain.

Prune dangling trees by removing leaves and their incident edges.
In particular, deleting a loop removes two incidences at its vertex,
leaving a leaf. Suppress vertices of degree two by concatenating their
incident paths. These operations preserve all face areas. The connected
graph has maximum degree three and cannot be a tree or a single cycle,
so it is cubic after suppression. Recompute \(n_F\) on this graph,
counting each occurrence of a concatenated path as one side.
Theorem~\ref{local} allows these piecewise smooth arcs.

The sum of capped areas in \eqref{defect} drops by at most \(a_F\).
The change in \(\mathcal D\) is therefore at most
\[
 -\frac25 C(a_F)+qa_F<0,
\]
by \(2C(\eps)/5>q\eps\) and monotonicity of \(C(z)/z\).
Each deletion reduces the number of faces by one, so the procedure stops.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{global} assuming Theorem~\ref{local}]
Write \(V,E,f\) for the numbers of vertices, edges and faces of \(G_*\).
Since \(3V=2E\) and \(V-E+f=2\), we have
\[
 \sum_F(6-n_F)=6f-2E=12.
\]
Every edge contributes twice with opposite orientations, so
\(\sum_F T(\partial F)=0\), including for bridges. Summing \eqref{goal}
now gives
\[
 0\le\mathcal D(G_*)\le\mathcal D(\Net)=2J(\mathcal E)-6p\le0.
\]
No edge was deleted. Since \(\Net\) was already cubic, no pruning or
suppression occurred either. Hence \(G_*=\Net\), and every local
inequality is an equality on an original, single-labeled face.
All faces are regular squares of area \(A\), hence there are six, one per
label. Match one face to a face of the spherical cube by an isometry.
An edge and a choice of side of its great circle determine the adjacent
regular square uniquely, so the square across the edge is its reflection.
The dual graph is connected, and the matching extends to all six faces.
The cube itself attains the stated length.
\end{proof}

\section{Short walks and the cost of straightening an arc}\label{short}

\subsection{Area identities in a hemisphere}
For a closed walk of length \(L\) let \(z\in[0,2\pi]\) be the distance
of its area class from zero in \(\mathbb R/4\pi\mathbb Z\). We call \(z\)
the \emph{absolute principal area}, including the value \(2\pi\) for the
exceptional class. Then
\begin{equation}\label{iso}
 L\ge C(z).
\end{equation}
Indeed, split a generic polygonal walk at its crossings into simple loops,
with absolute principal areas \(z_j\). The triangle inequality on the
circle gives \(z\le\sum_j z_j\). If the sum is at most \(2\pi\), monotonicity
and subadditivity of \(C\) give \(C(z)\le\sum_j C(z_j)\). If the sum
exceeds \(2\pi\), use \(C(z)\le2\pi\) and \(C(z_j)\ge z_j\).
The simple-loop inequality now proves \eqref{iso}. Piecewise smooth walks
admit uniformly converging generic polygonal approximations with lengths
converging to \(L\). To see continuity of the area class, let
\(\gamma,\eta\) be two such parametrized walks at uniform Euclidean
distance \(\rho<1/2\). For \(0\le t\le1\) set
\[
 V(s,t)=(1-t)\gamma(s)+t\eta(s),\qquad F(s,t)=V(s,t)/|V(s,t)|.
\]
Since \(|V|\ge1-\rho\), we have \(|F_t|\le2\rho\) and
\(|F_s|\le2((1-t)|\gamma'|+t|\eta'|)\) almost everywhere.
This homotopy represents the area difference modulo \(4\pi\), with
absolute integral bounded by \(2\rho(L_\gamma+L_\eta)\), which tends
to zero for uniformly close walks of bounded length.

\begin{lem}\label{hemisphere}
If \(L<2\pi\), the walk and all its shortest chords lie in one open
hemisphere. Let \(d_i\) be the chord lengths and let \(a_g,L_g\) be the
principal area and length of the resulting geodesic polygon. Then
\begin{equation}\label{lift}
 a=a_g+\sum_i x_i,\qquad L_g=\sum_i d_i\le L
\end{equation}
as equalities and inequalities of real numbers.
\end{lem}
\begin{proof}
For a nonconstant arclength parametrization \(\gamma\), set
\(M=\int_0^L\gamma(s)\dd s\). Spherical distance is bounded by the shorter
parameter distance. Hence for every \(t\),
\[
 M\cdot\gamma(t)\ge 2\int_0^{L/2}\cos s\dd s=2\sin(L/2)>0 .
\]
The open hemisphere centered at \(M/|M|\) is geodesically convex. In polar
coordinates about its center the area form has primitive
\(\omega=(1-\cos r)\,\mathrm d\theta\), smooth at the pole, of norm
\(\tan(r/2)<1\). Its integral on every loop there of length below \(2\pi\)
is the principal area, since the absolute integral is below \(2\pi\).
Each arc closed by its chord has length at most \(L\), the complementary
path also joining the endpoints. Integrating \(\omega\) and cancelling
chords proves \eqref{lift}. For a constant walk the assertion is immediate.
\end{proof}

\subsection{Reflection and length excess}

\begin{lem}[Reflection]\label{reflection}
Suppose \(L<2\pi\) and \(a>0\). Put \(X_-=\sum_{x_i<0}|x_i|\). Then
\[
 a+2X_-<2\pi,\qquad L\ge C(a+2X_-).
\]
For an individual arc of length \(\ell<\pi\), its signed area \(x\) satisfies
\begin{equation}\label{diam}
 |x|\le D(\ell):=\pi-\sqrt{\pi^2-\ell^2}.
\end{equation}
\end{lem}
\begin{proof}
Reflect each negative arc in the great circle containing its chord. If the
endpoints coincide, use any great circle through the common point.
Reflection fixes the chord pointwise and reverses the orientation of the
sphere, changing \(x_i\) to \(-x_i\). The new walk has the same length and
the same oriented chord polygon. Apply Lemma~\ref{hemisphere} to each walk
separately. Although their hemispheres can differ, the polygon has the
same principal area in both identities. Subtracting gives principal area
\(a+2X_-\) for the new walk. Applying \eqref{iso} proves the first assertion.

For a single arc, follow it by the reverse of its reflection. The two
chords cancel, and \eqref{lift} gives principal area \(2x\) for the walk
of length \(2\ell<2\pi\). Thus \(|x|<\pi\) and
\(\ell^2\ge |x|(2\pi-|x|)\), which gives \eqref{diam}.
\end{proof}

The following estimate retains the distance between the endpoints. In
particular, it controls small changes in area when a nearly geodesic arc
is straightened.

\begin{lem}[Length excess]\label{excess}
Let an arc of length \(0\le\ell<\pi\) have chord length \(d\) and signed
area \(x\). Then
\begin{equation}\label{polar}
 x^2\le H(\ell)(\ell-d),\qquad H(\ell)=4\tan(\ell/2)-2\ell .
\end{equation}
\end{lem}
\begin{proof}
Use polar coordinates about the initial point and arclength \(s\). The arc
avoids the antipode, and the radial closing chord contributes zero to the
integral of \(\omega\). For each initial subarc the integral represents
its area modulo \(4\pi\). It varies continuously from zero and, by
\eqref{diam}, the principal areas stay in \((-\pi,\pi)\). The integral
therefore gives \(x\) itself.

The radial coordinate satisfies \(r(s)\le s\), \(r(\ell)=d\), and
\(r'^2+\sin^2 r\,\theta'^2=1\) almost everywhere away from the pole.
There \((1-\cos r)|\theta'|=\tan(r/2)\sqrt{1-r'^2}\).
At every return to the pole the smooth form \(\omega\) vanishes,
so such returns contribute nothing to the integral. Using
\(1-r'^2\le2(1-r')\) and Cauchy--Schwarz gives
\[
 |x|\le\int_0^\ell\tan(s/2)\sqrt{1-r'^2}\dd s
 \le\left(2\int_0^\ell\tan^2(s/2)\dd s\right)^{1/2}
    \left(\int_0^\ell(1-r')\dd s\right)^{1/2}.
\]
The squared factors are \(H(\ell)\) and \(\ell-d\), respectively.
\end{proof}

\smallskip\noindent\emph{Sharpness near a geodesic.}
Fix \(0<d<\pi\). Parametrize an arc by \(0\le r\le d\) with
\(\theta(r)=t\tan(r/2)\). Then \(\theta'(r)=t/(1+\cos r)\).
For \(I=\int_0^d\tan^2(r/2)\dd r=H(d)/2\), the area and length are
\[
 x=tI,\qquad
 \ell=\int_0^d\sqrt{1+t^2\tan^2(r/2)}\dd r
     =d+\tfrac12t^2 I+O(t^4).
\]
Thus \(x^2/(H(\ell)(\ell-d))\to1\) as \(t\to0\).

\section{Geodesic polygons of prescribed area}\label{polygons}

For \(n\ge3\) and \(0\le w\le2\pi\) define
\begin{equation}\label{regular}
 P_n(w)=2n\arccos\left(\frac{\cos(\pi/n)}
                  {\cos((\pi-w/2)/n)}\right).
\end{equation}
This is the perimeter of the regular geodesic \(n\)-gon of area \(w\),
as follows by cutting it into \(n\) congruent triangles from its center
and using the spherical cosine rule for angles. At the endpoints we use
the limiting values. For \(0<w<2\pi\), set \(z=(\pi-w/2)/n\),
\(k=\cos(\pi/n)\) and \(W=\sqrt{\cos^2 z-k^2}\). Then
\begin{equation}\label{der}
 P_n'(w)=\frac{k\tan z}{W},\qquad
 -P_n''(w)=\frac{k}{2n}
 \left(\frac{\sec^2 z}{W}+\frac{\sin^2 z}{W^3}\right).
\end{equation}
Thus \(P_n\) is increasing and concave. For \(n=4\) and \(w=A\) we have
\(z=\pi/6\), \(k=1/\sqrt2\) and \(W=1/2\). Hence \(P_4(A)=p\) and
\(P_4'(A)=(1/\sqrt2)(1/\sqrt3)/(1/2)=\sqrt{2/3}=b\).

We need the comparison with regular polygons for walks that can cross
themselves. Both the proof and the estimate in Section~\ref{square} use
the solid-angle formula \cite{OS}. For a geodesic triangle of perimeter
below \(2\pi\), with vertices \(X,Y,Z\), sides \(u,v,w\) and signed area
\(E\), it takes the form
\begin{equation}\label{solid}
 \exp(\mi E/2)=
 \frac{1+X\cdot Y+Y\cdot Z+Z\cdot X+\mi\det(X,Y,Z)}
      {4\cos(u/2)\cos(v/2)\cos(w/2)} .
\end{equation}
The denominator is the modulus of the numerator, by the Gram determinant
identity. The argument lies in \((-\pi,\pi)\) by Lemma~\ref{hemisphere}.

\begin{lem}[Polygon comparison]\label{polygon}
A closed geodesic walk with \(n\ge3\) sides, length below \(2\pi\) and
positive principal area \(w\) has length at least \(P_n(w)\).
Equality requires a positively oriented regular polygon traversed once.
\end{lem}
\begin{proof}
Fix a perimeter \(D_0\in(0,2\pi)\) and maximize principal area over
ordered \(n\)-tuples of vertices with this perimeter, allowing repetitions.
All sides are at
most \(D_0/2<\pi\). The constraint set is compact and the principal area
is continuous by Lemma~\ref{hemisphere}, using a common hemisphere for
nearby tuples. The regular example gives positive maximum.

\smallskip\noindent\emph{Stationarity.}
First consider a maximizing tuple with all sides positive, of any given
number of vertices. At a vertex let \(u_-,u_+\) be the outgoing unit
tangents towards the previous and next vertices, and let \(d_-,d_+\)
be the two side lengths. Write \(t_\pm=\tan(d_\pm/2)\) and let \(J_0\)
denote the positive quarter turn in the tangent plane. The gradients
with respect to that vertex are
\[
 \nabla L=-(u_-+u_+),\qquad
 \nabla a=J_0(t_-u_--t_+u_+).
\]
For the second formula, move \(Y\) to \(Y'\) between neighbors \(X,Z\).
The change of area equals the sum of the signed areas of
\((X,Y',Y)\) and \((Y,Y',Z)\) for small motions. Differentiating
\eqref{solid}, the first triangle contributes
\((Y\times X)/(1+X\cdot Y)=t_-J_0u_-\) to the gradient. The second
contributes the other term.

The full perimeter gradient is nonzero, since otherwise the walk would
continue straight around a great circle of length at least \(2\pi\).
Hence \(\nabla a=\mu\nabla L\) at each vertex with a common multiplier.
In particular, no vertex can be a straight continuation, where
\(u_-=-u_+\) and only the perimeter gradient at that vertex vanishes.

This also excludes zero sides in the original maximizer. If there are
any, suppress consecutive repetitions cyclically. At least three vertices
remain, since a constant walk or a segment traversed in both directions
has zero area. Use one freed vertex to bisect a positive side. This gives a positive-sided
maximizer for its new number of vertices, since any competitor can be
padded to \(n\) vertices by repetitions. Its midpoint is a straight
continuation, a contradiction.

\smallskip\noindent\emph{Equal sides and equal turns.}
The multiplier cannot vanish. If it did, every vertex would have
\(u_-=u_+\) and \(d_-=d_+\), giving a walk that retraces one segment
and has zero area. A reversal \(u_-=u_+\) at even one vertex would force
\(\mu=0\) by taking the scalar product with \(u_-\). Thus the two
directions are linearly independent at each vertex. Taking the scalar
product of the multiplier equation with \(J_0(u_-+u_+)\) gives
\[
 (t_--t_+)(1+u_-\cdot u_+)=0.
\]
All sides therefore have length \(d=D_0/n\). Write \(v=-u_-\),
\(w_+=u_+\) and let \(\phi\in(-\pi,\pi)\) be the signed turn from \(v\)
to \(w_+\). Since
\(w_+-v=\tan(\phi/2)J_0(v+w_+)\), the multiplier equation becomes
\(\mu\tan(\phi/2)=\tan(d/2)\). All turns agree.

\smallskip\noindent\emph{Excluding repeated and star polygons.}
The rotation carrying the first directed edge to the second now carries
each directed edge to its successor. Its \(n\)-th power fixes the first
directed edge and hence is the identity. The vertices lie on a circle,
with absolute rotation angle \(\theta=2\pi j/n\le\pi\) for an integer
\(j\ge1\). A great circle would force length at least \(2\pi\), and
\(\theta=\pi\) would give a reversal. Choose the pole on the rotation
axis nearer the vertices. The \(n\) triangles from that pole have the
same orientation and their areas add as real numbers by integration in
the polar hemisphere. Their equal radial sides have length
\(\rho<\pi/2\), so the base angles \(\psi\) are acute. Indeed, the cosine
rule gives \(\cos\psi=\cot\rho\,\tan(d/2)>0\).
The cosine rule for angles yields
\(\sin\psi=\cos(\theta/2)/\cos(d/2)\). Taking the acute branch gives
each triangle unsigned area
\[
 E(\theta)=\theta+2\arcsin\!\left(
   \frac{\cos(\theta/2)}{\cos(d/2)}\right)-\pi .
\]
Here \(d=D_0/n<2\pi/n\le\theta\), so the argument of the inverse sine
lies in \((0,1)\). Differentiating gives
\[
 E'(\theta)=1-\frac{\sin(\theta/2)}
                  {\sqrt{\cos^2(d/2)-\cos^2(\theta/2)}}<0 .
\]
Indeed the squared denominator is
\(\sin^2(\theta/2)-\sin^2(d/2)<\sin^2(\theta/2)\) since \(d>0\).
Positive orientation and \(j=1\) thus give the unique maximum up to
rotation and choice of starting vertex. Inverting the regular polygon
area formula proves the lemma.
\end{proof}

\section{Reduction to a quadrilateral}\label{reduction}

We now prove Theorem~\ref{local} by characterizing all walks satisfying
the reverse weak inequality. Write \(h=\min\{a,A\}\), \(\delta=A-h\)
and \(R_n=p+(4-n)c\). Separate the two signs of the correction by setting
\[
 S=\sum_{x_i>0}\min\{x_i,\la\ell_i\},\qquad
 U=\sum_{x_i<0}\min\{-x_i,\la\ell_i\}.
\]
Thus \(T=S-U\) and \(S+U\le\la L\). Assume throughout that
\begin{equation}\label{candidate}
 L+b(S-U)\le qh+c(6-n)=R_n-q\delta .
\end{equation}
All numerical comparisons below are justified in
Section~\ref{checks} and Appendix~\ref{code}.

\subsection{Small areas and walks with at most two sides}
For \(n=1\) the chord is constant and the correction is
\(\min\{a,\la L\}\ge\min\{h,\la C(h)\}\).
For \(\eps\le h\le1.1\), we have \(C(h)>qh+5c\).
For \(1.1\le h\le A\), we have \(h/C(h)>\la\) and
\((1+b\la)C(h)>qh+5c\). Each affine comparison follows by concavity
from the endpoints, and the ratio is increasing. Both cases contradict
\eqref{candidate}.

For \(n\ge2\) use the lower bound
\(L+bT\ge(1-b\la)C(h)\). It exceeds \(qh+4c\) on \([\eps,1.1]\)
by the endpoint tests. If \(0<h<\eps\), the hypothesis of
Theorem~\ref{local} requires \(n\ge6\), and monotonicity of \(C(h)/h\)
gives \((1-b\la)C(h)>qh\). We are left with \(n\ge2\), \(h>1.1\) and
\begin{equation}\label{shortbound}
 L\le \frac{R_n}{1-b\la}\le\frac{R_2}{1-b\la}<2\pi .
\end{equation}
In particular there are no exceptional arcs. By Lemma~\ref{reflection},
\(h+2U\le a+2X_-<2\pi\), so
\begin{equation}\label{disk}
 L+bT\ge C(h+2U)-bU+bS.
\end{equation}

For \(u\ge0\) and \(A+2u\le2\pi\), concavity gives
\begin{equation}\label{increment}
 C(A+2u)-bu\ge C(A)
 \ \Longrightarrow\
 C(h+2U)-bU\ge C(h)
 \quad(0\le U\le u,\ 0\le h\le A).
\end{equation}
Indeed, for \(U=u\) the increment \(C(h+2u)-C(h)\) decreases with \(h\).
For intermediate \(U\) use concavity in \(U\).

Suppose \(n=2\). The two chords cancel, so \(x_1+x_2=a\).
For \(z\ge0\) put \(v=\min\{z,\pi\}\) and
\[
 f(z)=\min\{z,\la\sqrt{v(2\pi-v)}\}.
\]
This nondecreasing concave function vanishes at zero and is subadditive.
For each positive arc with \(\ell_i<\pi\), \eqref{diam} gives
\(\ell_i\ge\sqrt{x_i(2\pi-x_i)}\). For \(\ell_i\ge\pi\), use
\(\sqrt{v(2\pi-v)}\le\pi\). Thus each positive arc contributes at least
\(f(x_i)\), and
\[
 S\ge f(h)=\la\sqrt{h(2\pi-h)},
\]
since \(h>1.1>2\pi\la^2/(1+\la^2)\).
By \eqref{shortbound}, \(U\le\la R_2/(1-b\la)<1.28\).
Condition \eqref{increment} holds for \(u=1.28\). It follows from
\eqref{disk} that
\[
 L+bT\ge C(h)+b\la\sqrt{h(2\pi-h)}>qh+4c .
\]
The strict inequality follows by concavity from \(h=1.1,A\). This
excludes two sides.

\subsection{Bounds on the number of sides and the corrections}
For \(n\ge3\), \eqref{shortbound} gives \(U<1.253\). Write
\[
 G_n(h,U)=C(h+2U)-bU-qh-c(6-n).
\]
By \eqref{candidate} and \eqref{disk}, \(G_n(h,U)+bS\le0\).
The function \(G_n\) is jointly concave on
\([1.1,A]\times[0,1.253]\) and increases with \(n\).
The following rectangles have strictly positive values at all four
corners, hence throughout.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Function & Range of \(h\) & Range of \(U\)\\
\midrule
\(G_3\) & \([1.1,1.8]\) & \([0,1.253]\)\\
\(G_7\) & \([1.8,A]\) & \([0,1.253]\)\\
\(G_n,\ 3\le n\le6\) & \([1.8,A]\) & \([u_n,1.253]\)\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{@{}cc@{}}
\toprule
\(n\)&\(u_n\)\\\midrule
3&0.58\\
4&0.33\\
5&0.20\\
6&0.10\\\bottomrule
\end{tabular}
\end{center}
Thus \(h>1.8\), \(3\le n\le6\) and \(U<u_n\). For each \(u_n\)
the hypothesis of \eqref{increment} holds. Since \(C'(1.8)<q-b\),
\[
 bS\le R_n-q\delta-C(h)
 \le R_n-C(A)-\big(q-C'(1.8)\big)\delta .
\]
Putting \(s_n=(R_n-C(A))/b\) and \(y=U-S-\delta\) gives
\begin{equation}\label{strip}
 S+\delta\le s_n,\qquad -s_n\le y\le u_n,\qquad
 L\le R_n+by-(q-b)\delta .
\end{equation}
The variable \(y\) measures the change in the lower bound for the
polygon area relative to \(A\). Only a positive area exceeding its
truncation threshold can make \(a_g\) smaller than \(A+y\).

\subsection{A positive arc exceeding the threshold}
Suppose \(x_i>\la\ell_i\) for some \(i\), and write
\((\ell,x)=(\ell_i,x_i)\). By \eqref{strip},
\(\ell\le s_n/\la\le s_3/\la<\pi\). From \(\la\ell<x\le D(\ell)\)
we obtain
\[
 \ell>\frac{2\pi\la}{1+\la^2}>1.247 .
\]
Since \(\la\cdot1.247>s_5\) and \(2\la\cdot1.247>s_3\), exactly one
positive arc exceeds its threshold, and \(n=3\) or \(4\). The actual
positive areas sum to \(S+x-\la\ell\), and the absolute negative areas
sum to at least \(U\). Equation~\eqref{lift} gives
\[
 a_g\ge A+y-x+\la\ell .
\]
For \(n=3,4\) the interval calculation in Section~\ref{checks} gives
\begin{equation}\label{sat}
 P_n(A+y-x+\la\ell)+\frac{x^2}{H(\ell)}>R_n+by
\end{equation}
on the domain
\[
 -s_n\le y\le u_n,\qquad 1.247\le\ell\le s_n/\la,\qquad
 \la\ell\le x\le D(\ell).
\]
It also gives \(0<A+y-x+\la\ell<2\pi\). The chord polygon may have
constant sides, which Lemma~\ref{polygon} permits by allowing repeated
vertices. By Lemmas~\ref{excess}
and~\ref{polygon}, \(L_g\) is at least the first term on the left of
\eqref{sat} and \(L-L_g\) is at least the second. This contradicts
\eqref{strip}.

\subsection{The remaining polygons}
We now have \(x_i\le\la\ell_i\) on every positive arc. Negative areas
may still be truncated. Equation~\eqref{lift} gives
\(a_g\ge h+U-S=A+y>0\). Consequently
\begin{equation}\label{remaining}
 P_n(A+y)\le L_g\le L\le R_n+by-(q-b)\delta.
\end{equation}
For \(n=3,5,6\), the strict inequality \(P_n(A+y)>R_n+by\) holds
at \(y=-s_n,u_n\) and hence throughout by concavity. We are left with
\(n=4\), where the line \(p+by\) is tangent to \(P_4(A+y)\) at zero.

\section{The square and the equality case}\label{square}

For \(n=4\) the interval in \eqref{strip} lies in \([-0.295,0.33]\).
Both terms in \(-P_4''\) in \eqref{der} decrease as the area increases,
and \(-P_4''(A-0.295)<0.52\). Set \(\kappa=0.52/2=0.26\).
Taylor's theorem gives
\(P_4(A+y)\ge p+by-\kappa y^2\). Hence \eqref{remaining} implies
\begin{equation}\label{slack}
 0\le L-L_g\le\kappa y^2-(q-b)\delta,\qquad L\le p+by<5.194 .
\end{equation}
To obtain a competing lower bound from Lemma~\ref{excess} we need a
uniform upper bound on the individual arc lengths. We first treat the
chords.

\subsection{A bound on the longest side}

\begin{lem}\label{long}
Let \(-0.295\le y\le0.33\). A geodesic quadrilateral of principal area
at least \(A+y\) and perimeter at most \(p+by\) has every side shorter
than \(1.71\).
\end{lem}
\begin{proof}
Put \(B=p+by\) and \(d=1.71\). Suppose a distinguished side has length
at least \(d\).

\smallskip\noindent\emph{Changing two consecutive sides.}
For consecutive sides of lengths \(u,v\), fix the shortest geodesic
between the outer endpoints as base and write \(z\) for its length.
Every side and diagonal has endpoint distance at most \(B/2<\pi\),
so this base is unique. The complementary path has length at least \(z\),
whence \(u+v+z\le B<2\pi\). Put
\[
 r=\cos(z/2),\qquad s=\cos((u+v)/2),\qquad t=\cos((u-v)/2).
\]
For unsigned triangle area \(E\), the real part of \eqref{solid} gives
\begin{equation}\label{pair}
 \cos(E/2)=\frac{r^2+st}{r(s+t)}.
\end{equation}
Here \(r>0\), \(s+t>0\) and \(|s|\le r\), since \(z\le u+v<2\pi-z\).
At fixed sum the derivative of the right side with respect to \(t\) is
\((s^2-r^2)/(r(s+t)^2)\le0\). Along the straight segment from \((u,v)\) to the equal pair,
\(|u-v|\) decreases and \(t\) increases. Thus even a partial averaging
step increases or preserves \(E\). For equal lengths \(t=1\), the
derivative with respect to \(s\) is \((1-r^2)/(r(s+1)^2)\ge0\), so
increasing their common length also preserves or increases \(E\).

The triangle inequalities persist during averaging. For an equal pair
one may increase the sum as long as the new triangle perimeter stays below
\(2\pi\). A zero base simply gives a retraced pair. Choose the replacement
triangle with nonnegative orientation. Applying \eqref{lift} before and
after replacing the two-side path by its base shows that the signed
quadrilateral area cannot decrease, even for a crossed quadrilateral.

\smallskip\noindent\emph{Reduction of the side lengths.}
Equalize two consecutive sides other than the distinguished side and
increase their sum until the perimeter is \(B\). The complementary path
ensures the triangle perimeter stays at most \(B\). Now average adjacent
pairs cyclically, stopping as soon as the distinguished length reaches
\(d\), with a partial averaging step if needed. If continued indefinitely,
these averages would converge to \(B/4<d\). Indeed, each averaging
decreases the sum of squared deviations from the mean by half the squared
difference of the pair. The changes thus tend to zero, and every adjacent
pair is visited in each cycle, so all adjacent differences tend to zero.

With the distinguished side fixed at \(d\), repeat the averaging along
the chain of the other three sides. Their lengths converge to
\(e=(B-d)/3\) by the same argument. Compactness gives a convergent
subsequence of vertex tuples. Principal area is continuous at the limit
since the perimeter is \(B<2\pi\). Each step preserves the lower bound,
so the limit has lengths \(d,e,e,e\) and area at least \(A+y\).

\smallskip\noindent\emph{Eliminating the diagonal.}
Cut across the diagonal of length \(z\) separating the pairs \((d,e)\)
and \((e,e)\). Let \(E_1,E_2\) denote the unsigned triangle areas.
By \eqref{lift}, \(E_1+E_2\ge A+y\). With \(r=\cos(z/2)>0\),
equation~\eqref{solid} gives
\[
 \cos(E_1/2)=ir+j/r,\qquad \cos(E_2/2)=kr+m/r ,
\]
where
\[
 i=\frac1{2\cos(d/2)\cos(e/2)},\qquad
 j=\frac{i(\cos d+\cos e)}2,\qquad
 k=\frac1{1+\cos e},\qquad m=k\cos e .
\]
The interval calculation in Section~\ref{checks} gives \(i,j,k,m>0\) and
\begin{equation}\label{weighted}
 4(i+2k)(j+2m)>5+4\cos((A+y)/2).
\end{equation}
In particular \(E_1,E_2<\pi\), since their half-angle cosines are positive.
Put \(\alpha=E_1/2\) and \(\beta=E_2/2\). To remove \(r\), take a weighted
sum of the two half-angle cosines. The weights \(1,2\) work uniformly
over the full range of \(y\) by \eqref{weighted}. The arithmetic--geometric
mean inequality and projection onto the real axis give
\begin{align*}
 4(i+2k)(j+2m)
 &\le \big((i+2k)r+(j+2m)/r\big)^2\\
 &= (\cos\alpha+2\cos\beta)^2\\
 &\le \left|\exp(\mi\alpha)+2\exp(-\mi\beta)\right|^2\\
 &=5+4\cos(\alpha+\beta)
 \le 5+4\cos((A+y)/2).
\end{align*}
The last step uses \((A+y)/2\le\alpha+\beta<\pi\).
This contradicts \eqref{weighted} for every possible diagonal.
\end{proof}

\subsection{Matching the quadratic bounds}
\begin{proof}[Conclusion of the proof of Theorem~\ref{local}]
By Lemma~\ref{long} and \eqref{slack}, each arc satisfies
\[
 \ell_i=d_i+(\ell_i-d_i)\le d_i+(L-L_g)
 <1.71+\kappa (0.33)^2<1.74 .
\]
Since \(H'(\ell)=2\tan^2(\ell/2)\), \(H\) is convex on \([0,\pi)\).
Thus \(H(0)=0\) implies that \(H(\ell)/\ell\) is increasing. It follows that
\[
 \sum_i H(\ell_i)\le L\frac{H(1.74)}{1.74}
 \le5.194\frac{H(1.74)}{1.74}<\frac1{\kappa}.
\]
Set \(t=U-S=y+\delta\). By Lemma~\ref{excess} and Cauchy--Schwarz,
\[
 t^2\le\left(\sum_i|x_i|\right)^2
 \le\left(\sum_i\sqrt{H(\ell_i)(\ell_i-d_i)}\right)^2
 \le\left(\sum_i H(\ell_i)\right)(L-L_g).
\]
Hence \(L-L_g\ge\kappa t^2\), strictly if \(t\ne0\).
Since \(y^2-t^2=-2y\delta-\delta^2\le0.59\delta\), \eqref{slack}
gives
\[
 0\le L-L_g-\kappa t^2
 \le\kappa (y^2-t^2)-(q-b)\delta
 \le\big(0.59\kappa-(q-b)\big)\delta\le0.
\]
The final coefficient is strictly negative. Thus \(\delta=0\) and
\(t=0\), whence \(y=0\). We obtain
\[
 p=P_4(A)\le P_4(a_g)\le L_g\le L\le p .
\]
Every arc is a shortest geodesic, and strict monotonicity gives
\(a=a_g=A\). Lemma~\ref{polygon} forces the regular square. Conversely
that square attains equality by \eqref{constants}.
\end{proof}

\section{Verification of the scalar inequalities}\label{checks}

The computation checks scalar bounds on explicit intervals. It uses no
discretization of walks or partitions. Appendix~\ref{code} contains the
program \file{}, which runs with \texttt{python3 -I check\_cube.py} on Python
3.8 or later using only the standard library. The program refuses to run
with assertions disabled. The SHA-256 digest of the program used for the
line references and both runs below is
\begin{center}
\small\texttt{b65f5d01079440cff33b90d00aa9c7ceb82944a54cbf38dd42f1cfc27b909554}
\end{center}

\subsection{Enclosures}
An interval with integer endpoints \(l,h\) represents
\([l/B,h/B]\), where \(B=10^{60}\). The program converts decimal strings
to fractions exactly and rounds lower bounds down and upper bounds up.
For multiplication it takes the extremes of the four endpoint products.
Division uses a reciprocal of a strictly positive interval. Integer square
roots bound \(\sqrt{x}\) on nonnegative intervals. Strict comparisons
require separation of the two enclosures.

For sine and cosine the Taylor polynomials at zero through degree \(38\)
have error at most \(4^{39}/39!\) on \([-4,4]\). The program adds this
error in both directions. The elementary bounds \(3<\pi<4\) identify
the sine zero bracketed by the sign tests. Monotonicity of cosine on
\((0,\pi)\) similarly gives the enclosure of \(p\). For \(0<w,D_0<2\pi\),
\eqref{regular} turns the test \(P_n(w)>D_0\) into
\begin{equation}\label{coscheck}
 \cos\!\left(\frac{D_0}{2n}\right)
 \cos\!\left(\frac{\pi-w/2}{n}\right)-\cos(\pi/n)>0 .
\end{equation}
All angles used in the comparison are in the first quadrant.

\subsection{Domains and termination}
The table identifies the tests that use only endpoint evaluations.
In the row for \(G_n\), positivity for \(G_7\) at \(h=1.8\) follows from
\(G_7>G_3\) there.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Estimate & Lines of \file\\
\midrule
Face deletion and the bound on merged areas & 159--160\\
One side, small areas and the perimeter bound & 161--167\\
Reflection and the two-sided case & 169--173\\
Corner values of \(G_n\), slope and polygon comparisons & 174--189\\
Threshold for a positive arc & 192--194, 225\\
Taylor remainder and the length excess near equality & 229--239\\
\bottomrule
\end{tabular}
\end{center}

Two inequalities require subdivision.

For \eqref{sat}, with \(\ell,x\) fixed, the difference between the two
sides is concave in \(y\). It suffices to check \(y=-s_n,u_n\). Set
\[
 x=\la\ell+t\big(D(\ell)-\la\ell\big),\qquad
 (\ell,t)\in[1.247,s_n/\la]\times[0,1].
\]
This covers the required domain. Near the lower endpoint it also tests
values with \(D(\ell)<\la\ell\), where the original domain is empty.
On each rectangle the program checks both endpoints in \(y\) using
\eqref{coscheck} with \(w=A+y-x+\la\ell\) and
\(D_0=R_n+by-x^2/H(\ell)\), including the range tests on both arguments.
If a comparison is inconclusive, the program bisects alternately in
\(\ell\) and \(t\).

For \eqref{weighted} it suffices to bisect \([-0.295,0.33]\) in \(y\).
The program tests \(0<e<d\), \(0<\cos((A+y)/2)<1\), positivity of
the four coefficients and the strict inequality. Each bisection uses
a shared endpoint so that the two children cover the parent. Failure
to resolve a box by the depth limit stops the program with an error.
The completed run gives the following counts.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Inequality & Variables & Accepted boxes\\
\midrule
Positive arc, \(n=3\), \eqref{sat} & \(\ell,t\) &112\\
Positive arc, \(n=4\), \eqref{sat} & \(\ell,t\) &6\\
Longest side, \eqref{weighted} & \(y\) &40\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Dependence on the constants}\label{ranges}
The preceding proof uses the values in \eqref{constants}. To check how
much they can vary, run
\begin{center}
\texttt{python3 -I check\_cube.py -{}-ranges}
\end{center}
This calculation replaces three point inputs by closed intervals and
recomputes \(q\) from \(c\). It verifies all tests simultaneously for
\[
 0.1049\le c\le0.1051,\qquad
 0.20698\le\la\le0.20702,\qquad
 0.049\le\eps\le0.051 .
\]
It also uses \(d=1.67\) in place of \(1.71\) throughout the proof of
Lemma~\ref{long}, giving a stronger bound on the longest side.
The respective counts are \(116\), \(6\) and \(64\).
These intervals give a sufficient range of choices. We do not claim
that the range or the side bound is optimal.

\clearpage
\section{Scope of the result}\label{scope}

\paragraph{Small faces.}
The area cutoff in Theorem~\ref{local} cannot simply be dropped.
For a shrinking circle marked as one arc, \(L+bT\) tends to zero
while the right side of \eqref{goal} tends to \(5c>0\).
Nor do the local junction angles alone give a lower area bound.
For example, take a planar lens bounded by two circular arcs with
interior angles \(120^\circ\). Add the third outgoing ray at each
vertex to make three equal angles. Shrink the configuration about the
lens center and apply inverse stereographic projection. Circles and
lines map to circles, the angles are preserved, and the spherical
lens area tends to zero. This is a local example without the global
area or minimality constraints.

\paragraph{Other numbers of regions.}
The cancellation of the corrections holds for any number of faces.
But if a connected trivalent network has \(N\) faces with a common
number \(n\) of sides, Euler's formula gives \(n=6-12/N\). For \(N=8\)
and \(N=20\) this is not an integer. In those cases a sharp argument
with one face per label would have to allow different side counts.

\paragraph{Qualitative stability.}
Let \(\mathcal C=(C_1,\ldots,C_6)\) be the spherical cube. Define
\[
 d(\mathcal E,\mathcal C)=
 \min_{R\in O(3),\,\sigma\in S_6}
 \sum_{j=1}^6 |E_j\mathbin{\triangle}R C_{\sigma(j)}| .
\]
For every \(\eta>0\) the perimeter excess \(J-3p\) is bounded away
from zero on equal-area partitions with \(d\ge\eta\). Indeed, a sequence
violating this assertion would have uniformly bounded perimeters.
Compactness in \(BV\) on the sphere gives a subsequence converging in
\(L^1\) componentwise to an equal-area partition. Lower semicontinuity
of perimeter and Theorem~\ref{global} make the limit a spherical cube.
Comparing the subsequence to that fixed copy gives \(d\to0\), a
contradiction. This argument gives no explicit rate in \(\eta\).

\paragraph{Use of AI.}
Beniamin Bogosel proposed adapting Hales's spherical honeycomb method
to the six-region problem. ChatGPT was used extensively to develop the
argument, draft the manuscript and prepare the interval verification program.
The program verifies the scalar estimates. The geometric arguments are
given in Sections~\ref{partition}--\ref{square}.

\clearpage
\appendix
\section{Integer interval certificate}\label{code}
The following listing gives the entire program. To reproduce the file
with the digest in Section~\ref{checks}, save the source as
\texttt{Spherical\_cube\_Hexagon.tex} with Unix line endings and run
\begin{verbatim}
awk '/^\\end.Verbatim/{p=0} p; /^\\begin.Verbatim/{p=1}' \
    Spherical_cube_Hexagon.tex > check_cube.py
python3 -I check_cube.py
python3 -I check_cube.py --ranges
\end{verbatim}
Lines 1--110 implement interval arithmetic, 113--190 give the constants
and endpoint tests, and 191--265 verify the subdivision estimates and
the bounds near the square.
\newcommand{\codesize}{\fontsize{9}{10}\selectfont}
\renewcommand{\theFancyVerbLine}{\sffamily\scriptsize\color{black!55}\arabic{FancyVerbLine}}
\begin{Verbatim}[fontsize=\codesize,numbers=left,numbersep=10pt,firstnumber=1,numberblanklines=true]
"""Interval checks for the spherical cube paper. Python 3.8 or later.
Run with python3 -I check_cube.py. Add --ranges for the parameter box.
"""

from fractions import Fraction
from math import factorial, isqrt
from sys import argv

if not __debug__:
    raise RuntimeError("Enable assertions")
if argv[1:] not in ([], ["--ranges"]):
    raise SystemExit("usage: python3 check_cube.py [--ranges]")
ranges = bool(argv[1:])
B = 10**60


class Interval:
    """Closed interval [lo/B, hi/B] with outward rounding."""

    def __init__(self, lo, hi):
        assert isinstance(lo, int) and isinstance(hi, int) and lo <= hi
        self.lo, self.hi = lo, hi

    def __neg__(x):
        return Interval(-x.hi, -x.lo)

    def __add__(x, y):
        y = Q(y)
        return Interval(x.lo + y.lo, x.hi + y.hi)

    __radd__ = __add__

    def __sub__(x, y):
        return x + (-Q(y))

    def __rsub__(x, y):
        return Q(y) + (-x)

    def __mul__(x, y):
        y = Q(y)
        a = (x.lo * y.lo, x.lo * y.hi, x.hi * y.lo, x.hi * y.hi)
        return Interval(min(a) // B, -((-max(a)) // B))

    __rmul__ = __mul__

    def __truediv__(x, y):
        y = Q(y)
        assert y.lo > 0
        return x * Interval(B * B // y.hi, -((-B * B) // y.lo))

    def __rtruediv__(x, y):
        return Q(y) / x

    def __lt__(x, y):
        return x.hi < Q(y).lo

    def __gt__(x, y):
        return x.lo > Q(y).hi

    def __repr__(x):
        return f"[{x.lo},{x.hi}]/{B}"


def Q(z):
    """Enclose an exact number on the grid, or reuse an interval."""
    if isinstance(z, Interval):
        return z
    assert isinstance(z, (int, str, Fraction))
    w = Fraction(z) * B
    return Interval(w // 1, -((-w) // 1))


def span(left, right):
    return Interval(Q(left).lo, Q(right).hi)


def sqrt(x):
    assert x.lo >= 0
    return Interval(isqrt(x.lo * B), isqrt(x.hi * B) + 1)


def sq(x):
    return x * x


# Taylor polynomials through degree 38, remainder at most 4^39/39!
err = Q(Fraction(4**39, factorial(39)))
coscoef = [Q(Fraction((-1) ** i, factorial(2 * i))) for i in range(20)]
sincoef = [Q(Fraction((-1) ** i, factorial(2 * i + 1))) for i in range(19)]


def series(x, co):
    assert -4 < x < 4
    z = x * x
    v = co[-1]
    for a in co[-2::-1]:
        v = v * z + a
    return v


def cos(x):
    return series(x, coscoef) + span(-err, err)


def sin(x):
    return x * series(x, sincoef) + span(-err, err)


def tan(x):
    return sin(x) / cos(x)


# Constants and scalar functions. The elementary bound 3 < pi < 4
# identifies the sine zero and the decreasing branch of cosine.
pl = Q("3.14159265358979323")
ph = Q("3.14159265358979324")
assert sin(pl) > 0 and sin(ph) < 0, "Pi bracket unresolved. Check grid precision."
pi = span(pl, ph)
A = 2 * pi / 3
p0, p1 = Q("4.92383766936309"), Q("4.92383766936310")
assert cos(p0 / 4) > Q(1) / 3 > cos(p1 / 4)
p = span(p0, p1)
b = sqrt(Q(2) / 3)
c = span(".1049", ".1051") if ranges else Q(".105")
lam = span(".20698", ".20702") if ranges else Q(".207")
q = (p - 2 * c) / A


def C(a):
    return sqrt(a * (4 * pi - a))


def H(ell):
    return 4 * tan(ell / 2) - 2 * ell


def D(ell):
    return pi - sqrt(pi * pi - ell * ell)


def R(n):
    return p + (4 - n) * c


def s(n):
    return (R(n) - C(A)) / b


def poly(n, a, L):  # sufficient for P_n(a) > L
    assert 0 < a < 2 * pi and 0 < L < 2 * pi
    return cos(L / (2 * n)) * cos((pi - a / 2) / n) - cos(pi / n)


def gap(n, a, u):
    return C(a + 2 * u) - b * u - R(n) + q * (A - a)


# Face deletion and the small-area estimates.
m = span(".049", ".051") if ranges else Q(".05")
assert 6 * p * m / C(m) + A < 2 * pi and 2 * C(m) / 5 > q * m
assert (1 - b * lam) * C(m) > q * m + 5 * c
assert C(Q("1.1")) > q * Q("1.1") + 5 * c
assert (1 - b * lam) * C(Q("1.1")) > q * Q("1.1") + 4 * c
assert (1 + b * lam) * C(Q("1.1")) > q * Q("1.1") + 5 * c
assert (1 + b * lam) * C(A) > R(1) and Q("1.1") / C(Q("1.1")) > lam
assert (1 - b * lam) * 2 * pi > R(2)
assert A + Q("2.56") < 2 * pi and Q("1.1") > 2 * pi * lam * lam / (1 + lam * lam)
# Reflection and regular polygon comparison.
assert lam * R(2) / (1 - b * lam) < Q("1.28")
assert lam * R(3) / (1 - b * lam) < Q("1.253")
assert C(A + Q("2.56")) - b * Q("1.28") > C(A)
for a in [Q("1.1"), A]:
    assert C(a) + b * lam * sqrt(a * (2 * pi - a)) > q * a + 4 * c
for a in [Q("1.1"), Q("1.8")]:
    for v in [0, Q("1.253")]:
        assert gap(3, a, v) > 0
for v in [0, Q("1.253")]:
    assert gap(7, A, v) > 0
u = {3: Q(".58"), 4: Q(".33"), 5: Q(".2"), 6: Q(".1")}
assert (2 * pi - Q("1.8")) / C(Q("1.8")) < q - b
for n, upper in u.items():
    assert 0 < s(n) < A and A + upper < 2 * pi
    for v in [upper, Q("1.253")]:
        for a in [Q("1.8"), A]:
            assert gap(n, a, v) > 0
    assert C(A + 2 * upper) - b * upper > C(A)
    if n != 4:
        for y in [-s(n), upper]:
            assert poly(n, A + y, R(n) + b * y) > 0
print("Area, reflection and polygon endpoint checks passed.")
# Truncation on a positive arc. Check y at both ends by concavity.
l0 = Q("1.247")
assert l0 < 2 * pi * lam / (1 + lam * lam)
assert lam * l0 > s(5) and 2 * lam * l0 > s(3)


def split(z):
    mid = (z.lo + z.hi) // 2
    assert z.lo < mid < z.hi, f"Cannot bisect {z}. Increase the grid precision."
    return Interval(z.lo, mid), Interval(mid, z.hi)


def saturated(n, ell, t, depth=0):
    # x ranges from lambda*ell to D(ell). Use t in [0,1].
    X = lam * ell + t * (D(ell) - lam * ell)
    if H(ell) > 0 and X > 0 and A - s(n) - X + lam * ell > 0:
        ok = True
        for y in [-s(n), u[n]]:
            area = A + y - X + lam * ell
            level = R(n) + b * y - X * X / H(ell)
            if not (
                0 < level < 2 * pi and 0 < area < 2 * pi and poly(n, area, level) > 0
            ):
                ok = False
                break
        if ok:
            return 1
    assert depth < 45, (ell, t)
    if depth % 2 == 0:
        return sum(saturated(n, z, t, depth + 1) for z in split(ell))
    return sum(saturated(n, ell, z, depth + 1) for z in split(t))


for n in (3, 4):
    assert s(n) / lam < pi
    boxes = saturated(n, span(l0, s(n) / lam), span(0, 1))
    print("Truncated arc, n =", n, "boxes", boxes)
# Square near equality.
assert s(4) < Q(".295")
assert q - b > Q(".26") * Q(".59")
v = (pi - (A - Q(".295")) / 2) / 4
k = cos(pi / 4)
W = sqrt(sq(cos(v)) - k * k)
assert k / 8 * (1 / (sq(cos(v)) * W) + sq(sin(v)) / (W * W * W)) < Q(".52")
M = Q("1.74")
assert p + b * u[4] < Q("5.194")
assert Q(".26") * Q("5.194") * H(M) / M < 1
d = Q("1.67") if ranges else Q("1.71")
assert M - Q(".26") * sq(u[4]) > d and Q("5.194") < 4 * d


def quad(y, depth=0):
    e = (p + b * y - d) / 3
    g = cos((A + y) / 2)
    i = 1 / (2 * cos(d / 2) * cos(e / 2))
    j = i * (cos(d) + cos(e)) / 2
    k = 1 / (1 + cos(e))
    m = k * cos(e)
    # Weighted half-angle estimate, valid for every diagonal.
    if (
        0 < e < d
        and 0 < g < 1
        and i > 0
        and j > 0
        and k > 0
        and m > 0
        and 4 * (i + 2 * k) * (j + 2 * m) > 5 + 4 * g
    ):
        return 1
    assert depth < 25, y
    return sum(quad(z, depth + 1) for z in split(y))


print("Long-side intervals", quad(span("-.295", ".33")))
print("All checks passed.")
\end{Verbatim}
\end{document}